\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[nomath]{lmodern}
\usepackage[margin=26.5mm,top=26mm,bottom=26mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,needspace,fancyhdr}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{24,68,100}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
  urlcolor=linkblue,bookmarksnumbered=true,bookmarksopen=true,
  bookmarksopenlevel=1]{hyperref}
\hypersetup{pdftitle={Connectedness of the stability manifold of the projective plane},
  pdfauthor={Buer Baji},pdfsubject={A proposed proof of Conjecture 0.2 of Chunyi Li},
  pdfkeywords={Bridgeland stability, projective plane, exceptional bundles, Kronecker quivers}}
\allowdisplaybreaks[1]

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cN}{\mathcal N}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\HH}{\mathbb H}
\newcommand{\Ddual}{\mathbb D}
\newcommand{\ex}[1]{\langle #1\rangle_{\mathrm{ex}}}
\newcommand{\RHom}{\mathbf R\!\operatorname{Hom}}
\newcommand{\sheafHom}{\mathcal{H}\!om}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Coh}{Coh}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\supp}{Supp}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\thick}{thick}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\rep}{rep}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\pr}{pr}
\newtheorem*{mainthm}{Main Theorem}
\newtheorem{lem}{Lemma}
\newtheorem{prop}[lem]{Proposition}
\newtheorem*{constructionA}{Construction A}
\newtheorem*{constructionB}{Construction B}
\newcommand{\entry}[2]{\par\needspace{4\baselineskip}\pdfbookmark[2]{#1}{#2}}
\newcommand{\parthead}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}

\title{\vspace{-2.5em}\LARGE Connectedness of the stability manifold\\[3pt]
of the projective plane}
\author{Buer Baji}
\date{}
\begin{document}
\maketitle
\vspace{-2.4em}
\begin{abstract}
We prove Li's conjecture that the space of Bridgeland stability
conditions on the projective plane is connected. For a general stability
condition in any component, we study the Harder--Narasimhan filtration
of a skyscraper sheaf. If the sheaf is unstable, we show that, up to duality,
its first factor contains a stable exceptional bundle. The key observation is
that the length of this factor bounds the length of certain iterated
self-extensions. Projecting away from the exceptional bundle gives a heart
in the derived category of a Kronecker quiver. We recover the stability
condition from the projected heart and the central charge, even when the
heart has objects of infinite length.
\end{abstract}

\pdfbookmark[1]{Introduction}{intro}
\section*{Introduction}

Let \(X=\PP^{2}_{\C}\) and \(\cD=D^{b}(\Coh X)\). We write \(\Stab(X)\)
for the space of Bridgeland stability conditions on \(\cD\) satisfying the
support property with respect to the full lattice
\(\Lambda=K_{0}(X)=K_{\mathrm{num}}(X)\cong\Z^{3}\).
A stability condition is \emph{geometric} if all skyscraper sheaves are
stable of the same phase. We denote by \(\Stab^{\dagger}(X)\) the connected
component containing the geometric stability conditions.

Li proved that \(\Stab^{\dagger}(X)\) is contractible and that
\[
  \Stab^{\dagger}(X)=\Stab^{\mathrm{Geo}}(X)\cup\Stab^{\mathrm{Alg}}(X),
\]
where the algebraic part is the union of the families associated with full
exceptional triples of vector bundles \cite[Theorem~0.1]{Li}. We address Li's
conjecture that this component exhausts the stability manifold
\cite[Conjecture~0.2]{Li}.

\begin{mainthm}
The space of stability conditions on the projective plane satisfies
\[
  \Stab(\PP^{2})=\Stab^{\dagger}(\PP^{2}).
\]
In particular, it is connected and contractible.
\end{mainthm}

The first issue is to find a stable exceptional bundle without any prior
information about the heart. Fix a closed point \(x\) and write \(P_{x}\)
for the first Harder--Narasimhan factor of \(k_{x}=\OO_{x}\). Suppose that a
stable object \(S\) occurs as a simple subobject of \(P_{x}\) in its slice.
If a non-zero map \(S\to k_{x}\) extends along a sequence of non-split
self-extensions of \(S\), the resulting object embeds in \(P_{x}\). Its
length is thus bounded by that of \(P_{x}\). We use this bound twice.
First we prove
rigidity of the semistable factors of the cohomology sheaves of \(S\).
We then rule out negative cohomology by constructing an extension class
detected by a map \(H^{-1}(S)\to H^{0}(S)\).

We then rotate so that the exceptional bundle \(E\) has phase one.
Our heart projects to a bounded heart \(\cB\) in \(E^{\perp}\), and the
imaginary part of the central charge descends to the quotient. If \(\cB\)
is a length category, its simples complete \(E\) to an exceptional triple
up to shifts. Otherwise an infinite chain of subobjects determines the
orientation of the central charge on \(K_{0}(E^{\perp})\). This gives an
algebraic stability condition whose heart we identify with the given heart.

\needspace{7\baselineskip}
\parthead{Notation}
We put \(\Hom^{i}(A,B)=\Hom(A,B[i])\) and use \(\Hom^{<0}(A,B)=0\)
to mean vanishing for every \(i<0\). We write \(H^{i}\) for standard
cohomology and \(H^{i}_{\cA}\) for cohomology with respect to a heart \(\cA\).
We denote finite extension closure by \(\ex{-}\), and the smallest
triangulated subcategory closed under direct summands and containing
a collection by \(\thick(-)\). An object \(E\) is exceptional if
\(\RHom(E,E)\simeq\C\) in degree zero. We use the conventions of
\cite{Bri,BMS} for slicings and the support property.

\section{The extremal factors of a skyscraper sheaf}\label{sec:point}

Let \(\Sigma\) be a connected component of \(\Stab(X)\).
We may choose \(\sigma=(Z,\cP)\in\Sigma\) such that
\begin{equation}\label{eq:generic}
  u,v\in\Lambda\ \text{linearly independent over }\Q
  \quad\Longrightarrow\quad
  \Imag\bigl(Z(u)\overline{Z(v)}\bigr)\ne0 .
\end{equation}
Indeed, the central charge map is a local homeomorphism to
\(\Hom(\Lambda,\C)\) by the deformation theorem
\cite[Appendix~A]{BMS}. Each independent pair cuts out a proper closed
real algebraic subset to be avoided, and there are only countably many
pairs. We will refer to \eqref{eq:generic} as the genericity assumption.

The group \(G=\PGL_{3}(\C)\) fixes \(\sigma\) by
\cite[Corollary~3.5.2]{Pol}. The rationality hypothesis in that result
holds because the space of central charges of the corresponding component
is the whole of \(\Hom(\Lambda,\C)\). We give a direct argument for this
action in Appendix~\ref{app:group}.

For a closed point \(x\), put
\[
   p=\phi^{+}_{\sigma}(k_{x}),\qquad q=\phi^{-}_{\sigma}(k_{x}).
\]
These numbers are independent of \(x\) by transitivity. If \(p=q\), the
classes of all Jordan--H\"older factors of \(k_{x}\) are positive
rational multiples of \([k_{x}]\) by \eqref{eq:generic}. Since
\(\chi(\OO_{X},k_{x})=1\), the class \([k_{x}]\) is primitive, and these
multiples are positive integers. Thus \(k_{x}\) is stable and \(\sigma\)
is geometric. We assume from now on that \(p>q\).

Consider the duality
\[
  \Ddual F=\mathbf R\sheafHom(F,\OO_{X})[2].
\]
The dual stability condition \(\sigma^{\vee}\) has central charge
\(\overline{Z\circ\Ddual}\) and slicing
\(\cP^{\vee}(\phi)=\Ddual\cP(-\phi)\).
Duality reverses the Harder--Narasimhan (HN) filtration and changes the
sign of every phase. It therefore induces a continuous involution.
Since \(\Ddual k_{x}\simeq k_{x}\), this involution preserves the geometric
locus and hence the principal component.

\entry{Lemma 1. A stable factor with locally free cohomology}{mark.end}
\begin{lem}\label{lem:end}
After replacing \(\sigma\) by \(\sigma^{\vee}\) if necessary, there is a
stable object \(S\in\cP(p)\) with a non-zero map \(S\to k_{x}\) such that
\(H^{0}(S)\) has positive rank and every \(H^{i}(S)\) is locally free.
Moreover, \(g_{*}S\simeq S\) for all \(g\in G\). Here \(p\) denotes the
largest phase of \(k_{x}\) for the chosen stability condition.
\end{lem}
\begin{proof}
Write \(\cP(>t)\) for the extension closure of the slices of phase
greater than \(t\), and similarly for other intervals.
For \(F\in\cP(>p-1)\), we have \(\Hom(F,k_{y}[i])=0\) for every closed
point \(y\) and every \(i<0\). If \(H^{j}(F)\) were the highest non-zero
cohomology sheaf of \(F\) with \(j>0\), a point quotient of \(H^{j}(F)\)
would give a non-zero map \(F\to k_{y}[-j]\). Standard truncation now gives
\begin{equation}\label{eq:aisle}
 \cP(>p-1)\subseteq D^{\leq0}_{\Coh}(X),\qquad
 \Hom(H^{0}(F),k_{y})\xrightarrow{\sim}\Hom(F,k_{y})
 \quad(F\in\cP(>p-1)).
\end{equation}

Write \(P_{x}\) for the first HN factor of \(k_{x}\). In the triangle
\(P_{x}\to k_{x}\to C\to P_{x}[1]\), both \(C\) and \(C[-1]\)
belong to \(\cP(<p)\). Hence
\begin{equation}\label{eq:factor}
 \Hom(W,P_{x})\xrightarrow{\sim}\Hom(W,k_{x})
 \qquad (W\in\cP(p)).
\end{equation}
Take a simple subobject \(S\) of \(P_{x}\) in \(\cP(p)\) and a simple
quotient \(V\) of the last HN factor in \(\cP(q)\). We obtain non-zero
maps \(S\to k_{x}\) and \(k_{x}\to V\). For the dual stability condition,
\(T=\Ddual V\) plays the role of \(S\).

By \eqref{eq:factor}, every stable object of phase \(p\) admitting a
non-zero map to \(k_{x}\) is isomorphic to a simple subobject of \(P_{x}\).
There are only finitely many such isomorphism classes since
\(\cP(p)\) is a length category. In particular, the orbit of \(S\) under
the stabilizer \(G_{x}\) is finite up to isomorphism.

By \eqref{eq:aisle}, the support of \(H^{0}(S)\) contains \(x\).
If it contains another point, its translates under \(G_{x}\) cover \(X\),
since \(G_{x}\) acts transitively on \(X\setminus\{x\}\). There are only
finitely many distinct translates. Irreducibility gives
\(\supp H^{0}(S)=X\). In this case every \(g_{*}S\) admits a non-zero map
to \(k_{x}\), so the entire \(G\)-orbit is finite up to isomorphism.
The group \(G\) is generated by copies of the divisible group
\((\C,+)\) and has no non-trivial finite quotient. Thus \(g_{*}S\simeq S\)
for every \(g\). The locally free locus of each \(H^{i}(S)\) is a non-empty
\(G\)-invariant open subset of \(X\), hence is all of \(X\).
The same argument applies to \(T\).

It remains to exclude the case where both \(H^{0}(S)\) and \(H^{0}(T)\)
are supported at \(x\). Set \(L=S\otimes^{\mathbf L}T(-3)\).
Away from \(x\) both factors have cohomology in degrees at most \(-1\),
so \(H^{-1}(L)\) is supported at \(x\). Moreover
\(H^{0}(L)=H^{0}(S)\otimes H^{0}(T)(-3)\) is non-zero by Nakayama's
lemma. In the spectral sequence
\[
  H^{a}(X,H^{b}(L))\ \Longrightarrow\ \HH^{a+b}(X,L),
\]
the term at \((0,0)\) has no incoming differential. The only possible
outgoing differential has target \(H^{2}(X,H^{-1}(L))=0\).
Thus \(\HH^{0}(X,L)\ne0\), and Serre duality gives
\[
 \Hom(S,V)\cong\Hom(S\otimes^{\mathbf L}T,\OO_{X}[2])
             \cong\HH^{0}(X,L)^{*}\ne0 .
\]
This contradicts \(p>q\).
\end{proof}

\section{Iterated self-extensions and maps to a point}\label{sec:tower}

We use the stability condition chosen in Lemma~\ref{lem:end}, retaining
the notation \(\sigma,p,P_{x}\) after duality. Put
\(\ell_{x}=\operatorname{length}_{\cP(p)}(P_{x})\). Local finiteness gives
\(\ell_{x}<\infty\).

For \(M\in\cD\), an \emph{iterated self-extension of length \(n\)} consists
of \(M_{1}=M\) and triangles
\begin{equation}\label{eq:tower}
 M_{j-1}\xrightarrow{i_{j}}M_{j}\xrightarrow{\pi_{j}}M
   \xrightarrow{e_{j}}M_{j-1}[1],\qquad 2\leq j\leq n.
\end{equation}
Let \(\pi_{1}=\iota_{1}=\id_{M}\), and let
\(\iota_{j}=i_{j}\cdots i_{2}\colon M\to M_{j}\) for \(j\geq2\).
The extension class of two consecutive factors is
\[
 u_{M,j}=\pi_{j-1}[1]\circ e_{j}\in\Hom^{1}(M,M).
\]
We use the word length here to count the factors, without requiring
\(M\) to lie in a prescribed heart.

\entry{Lemma 2. A length bound for iterated self-extensions}{mark.length}
\begin{lem}\label{lem:uniserial}
Let \(S\in\cP(p)\) be stable and let \(S_{n}\) be an iterated
self-extension of \(S\) with \(u_{S,j}\ne0\) for \(2\leq j\leq n\).
If a morphism \(b\colon S_{n}\to k_{x}\) satisfies
\(b\circ\iota_{n}\ne0\), then \(n\leq\ell_{x}\).
\end{lem}
\begin{proof}
All the \(S_{j}\) belong to \(\cP(p)\), and \eqref{eq:tower} gives short
exact sequences in that category. Each sequence is non-split, since
\(u_{S,j}\ne0\) implies \(e_{j}\ne0\). A simple subobject of \(S_{j}\)
not contained in \(S_{j-1}\) would map isomorphically to the simple
quotient \(S\), splitting the sequence. Induction shows that
\(\iota_{n}(S)\) is the unique simple subobject of \(S_{n}\).

By \eqref{eq:factor}, \(b\) corresponds to a morphism \(S_{n}\to P_{x}\)
whose restriction to \(\iota_{n}(S)\) is non-zero. A non-zero kernel would
contain a simple subobject, so this morphism is a monomorphism. The
inequality follows by taking lengths in \(\cP(p)\).
\end{proof}

We give two constructions for use with Lemma~\ref{lem:uniserial}.
The first extends a morphism to a fixed target. The second passes from
self-extensions of the outer terms of a triangle to a self-extension of
the middle term.

\entry{Construction A. Extending a morphism}{mark.A}
\begin{constructionA}
Let \(a\colon M\to K\) be a morphism. Suppose that \(\Hom^{2}(M,M)=0\)
and that the map
\[
 a_{*}\colon\Hom^{1}(M,M)\longrightarrow\Hom^{1}(M,K),\quad
 v\longmapsto a[1]\circ v
\]
is surjective.
For each \(u\in\ker a_{*}\) and each \(n\geq2\), one can choose
\eqref{eq:tower} with \(u_{M,j}=u\) for all \(j\geq2\), together with
maps \(a_{j}\colon M_{j}\to K\) satisfying
\(a_{1}=a\) and \(a_{j}i_{j}=a_{j-1}\).
\end{constructionA}
\begin{proof}
Take \(e_{2}=u\). The equality \(a[1]u=0\) gives a lift \(a_{2}\).
Suppose the construction has been made up to \(j\geq2\).
The filtration of \(M_{j-1}\) gives \(\Hom^{2}(M,M_{j-1})=0\).
The long exact sequence of \eqref{eq:tower} therefore gives a lift
\(\widetilde e\colon M\to M_{j}[1]\) with \(\pi_{j}[1]\widetilde e=u\).
Choose \(v\in\Hom^{1}(M,M)\) such that
\(a[1]v=a_{j}[1]\widetilde e\), and set
\[
 e_{j+1}=\widetilde e-\iota_{j}[1]v .
\]
Since \(\pi_{j}\iota_{j}=0\) and \(a_{j}\iota_{j}=a\), we have
\[
 \pi_{j}[1]e_{j+1}=u,\qquad a_{j}[1]e_{j+1}=0 .
\]
Completing \(e_{j+1}\) to a triangle gives \(M_{j+1}\). The second
equality allows us to extend \(a_{j}\) to \(a_{j+1}\).
\end{proof}

The correction factors through the first copy of \(M\), so it leaves
the class of the last two factors unchanged. We may take \(K=0\)
when only the iterated self-extension is needed.

\entry{Construction B. Lifting a triangle}{mark.B}
\begin{constructionB}
Consider a triangle
\[
 P\xrightarrow{s}M\xrightarrow{r}Q\xrightarrow{\delta}P[1]
 \qquad\text{with}\qquad \Hom^{2}(Q,P)=0 .
\]
Given iterated self-extensions of \(P\) and \(Q\) of length \(n\), there
is an iterated self-extension of \(M\) of length \(n\) and triangles
\(P_{j}\to M_{j}\to Q_{j}\to P_{j}[1]\) compatible with the maps
\(i_{j}\) and \(\pi_{j}\) in \eqref{eq:tower}. In particular,
\begin{equation}\label{eq:nat}
 u_{M,j}s=s[1]u_{P,j},\qquad r[1]u_{M,j}=u_{Q,j}r
 \qquad(2\leq j\leq n).
\end{equation}
\end{constructionB}
\begin{proof}
We make the construction on complexes. The full strong exceptional
collection of Beilinson \cite{Bei} gives an equivalence
\[
 \cD\simeq K^{b}\bigl(\add\{\OO_{X},\OO_{X}(1),\OO_{X}(2)\}\bigr).
\]
In this model the ordinary Hom complex computes derived morphisms.
Taking cones successively, we can represent both iterated extensions by
filtered complexes with degreewise split filtrations.

At the \(j\)-th step write the differentials of \(P_{j}\) and \(Q_{j}\) as
\[
 D_{P}=\begin{pmatrix}d_{P_{j-1}}&b_{P}\\0&d_{P}\end{pmatrix},
 \qquad
 D_{Q}=\begin{pmatrix}d_{Q_{j-1}}&b_{Q}\\0&d_{Q}\end{pmatrix}.
\]
Represent \(\delta\) by a closed map of degree one. Suppose that the
connecting map at the previous step is represented by \(\delta_{j-1}\),
with \(\delta_{1}=\delta\). We seek a closed map of degree one
\[
 \delta_{j}=
 \begin{pmatrix}\delta_{j-1}&h\\0&\delta\end{pmatrix}
 \quad\text{such that}\quad D_{P}\delta_{j}+\delta_{j}D_{Q}=0.
\]
The only equation still to be solved is
\[
 d_{P_{j-1}}h+h d_{Q}=-b_{P}\delta-\delta_{j-1}b_{Q}.
\]
The right hand side is a closed map of degree two from \(Q\) to
\(P_{j-1}\). Its class vanishes since \(\Hom^{2}(Q,P)=0\) and
\(P_{j-1}\) is filtered by copies of \(P\). Thus \(h\) exists.

With the convention that the upper right entry represents the connecting
map, take \(M_{j}\) to be the complex on \(P_{j}\oplus Q_{j}\) with
differential \(\left(\begin{smallmatrix}D_{P}&\delta_{j}\\0&D_{Q}\end{smallmatrix}\right)\).
Reordering the summands gives a degreewise split exact sequence of complexes
\[
 0\longrightarrow M_{j-1}\longrightarrow M_{j}
   \longrightarrow M\longrightarrow0 .
\]
The inclusions and projections are chain maps. Naturality of the connecting
maps gives \eqref{eq:nat}.
\end{proof}

If in addition \(\Hom(P,Q)=0\), the exact sequences of the original
triangle give injections
\[
 \Hom^{1}(P,P)\hookrightarrow\Hom^{1}(P,M),\qquad
 \Hom^{1}(Q,Q)\hookrightarrow\Hom^{1}(M,Q).
\]
It follows from \eqref{eq:nat} that \(u_{M,j}\ne0\) whenever at least one
of \(u_{P,j}\) and \(u_{Q,j}\) is non-zero.

\section{A stable exceptional bundle}\label{sec:bundle}

Fix \(S\) as in Lemma~\ref{lem:end} and set \(n=\ell_{x}+1\).
All slopes and Hilbert polynomials are taken with respect to the class
\(H\) of a line. We will use Dr\'ezet's vanishing theorem in the form
of \cite[Theorem~4.2]{CHK}. For exceptional bundles \(B,A\) on \(X\),
\begin{equation}\label{eq:drezet}
  \mu(B)\leq\mu(A)\quad\Longrightarrow\quad
  \Ext^{i}(B,A)=0\qquad(i>0).
\end{equation}

Recall why every exceptional bundle \(F\) on \(X\) is slope-stable.
For a smooth cubic \(C\subset X\), restriction induces
\(\End(F)\cong\End(F|_{C})\) since
\(\Ext^{i}(F,F(-3))=0\) for \(i=0,1\) by Serre duality.
A simple bundle on a smooth elliptic curve is semistable. Indeed, if its
HN filtration were non-trivial, the extension of the remaining quotient
by the first HN factor would split by Serre duality. A saturated subsheaf
of \(F\) of larger slope would destabilize \(F|_{C}\) for a general
smooth cubic avoiding the singularities of the subsheaf and its quotient.
Thus \(F\) is slope-semistable. Writing \(r=\rk F\) and \(c_{1}(F)=cH\),
Riemann--Roch gives \(1=\chi(F,F)=r^{2}+(r-1)c^{2}-2r c_{2}(F)\).
Hence \(\gcd(r,c)=1\), which excludes equality of slopes in smaller rank.

\entry{Lemma 3. Decomposition of the cohomology sheaves}{mark.coh}
\begin{lem}\label{lem:coh}
Every non-zero cohomology sheaf of \(S\) is a direct sum of exceptional
bundles.
\end{lem}
\begin{proof}
Suppose that a factor \(G\) of the Gieseker HN filtration of some
\(H^{i}(S)\) has a non-zero self-extension. Since \(G\) is slope-semistable,
\[
 \Ext^{2}(G,G)\cong\Hom(G,G(-3))^{*}=0 .
\]
Apply Construction~A with \(K=0\) to obtain an iterated self-extension of
\(G\) of length \(n\) in which every consecutive class is the same
non-zero element of \(\Ext^{1}(G,G)\). Give all other factors split
iterated self-extensions. We now apply Construction~B to two filtrations.

First, reconstruct the cohomology sheaves along their Gieseker HN
filtrations. In a triangle \(P\to M\to Q\to P[1]\) arising at any step,
all the reduced Hilbert polynomials of the HN factors of \(P\) are
strictly greater than that of \(Q\). Thus \(\Hom(P,Q)=0\).
Also \(\mu_{\min}(P)\geq\mu(Q)\), so
\(\Hom^{2}(Q,P)=\Hom(P,Q(-3))^{*}=0\).

Next, reconstruct \(S\) along the standard truncation triangles. At the
step with \(P=\tau_{\leq j-1}S\) and \(Q=H^{j}(S)[-j]\), the standard
\(t\)-structure gives \(\Hom(P,Q)=0\). The groups contributing to
\(\Hom^{2}(Q,P)\) are
\[
 \Ext^{j-i+2}\bigl(H^{j}(S),H^{i}(S)\bigr),\qquad i\leq j-1.
\]
They vanish since \(X\) is a smooth surface.

At each step, the observation following Construction~B preserves the
non-vanishing of the consecutive classes. We obtain \(S_{n}\) with
\(u_{S,j}\ne0\) for every \(2\leq j\leq n\). Choose a non-zero map
\(H^{0}(S)\to k_{x}\). Since \(H^{0}(S)\) is locally free,
\(\Ext^{1}(H^{0}(S),k_{x})=0\), so this map extends successively over
the iterated self-extension of \(H^{0}(S)\). Composing with the projection
at the last truncation step gives a map \(S_{n}\to k_{x}\). On the first
copy of \(S\) it is the composite \(S\to H^{0}(S)\to k_{x}\), which is
non-zero by \eqref{eq:aisle}. This contradicts Lemma~\ref{lem:uniserial}.

Thus every such \(G\) is rigid and \(\chi(G,G)=\dim\End(G)>0\).
Let \(G_{a},G_{b}\) be any two Gieseker stable Jordan--H\"older factors
of \(G\), possibly equal. Their reduced Hilbert polynomials agree with
that of \(G\). On \(\PP^{2}\) this determines the Chern character divided
by the rank. Riemann--Roch gives
\[
 \frac{\chi(G_{a},G_{b})}{\rk(G_{a})\rk(G_{b})}
 =\frac{\chi(G,G)}{\rk(G)^{2}}>0 .
\]
As \(\Ext^{2}(G_{a},G_{b})=0\), we have \(\Hom(G_{a},G_{b})\ne0\), whence
\(G_{a}\simeq G_{b}\) by stability. Taking \(a=b\) and using
\(\End(G_{a})=\C\) yields \(\Ext^{1}(G_{a},G_{a})=0\).
It follows that \(G\) is a direct sum of copies of one exceptional sheaf.
By \cite[Proposition~2.9]{KO}, this sheaf is locally free, since
\(\PP^{2}\) contains no \((-1)\)-curves. Finally, the slopes of the
successive HN factors are non-increasing, so \eqref{eq:drezet} splits
the HN filtration by induction.
\end{proof}

\entry{Proposition 4. The stable object is an exceptional bundle}{mark.bundle}
\begin{prop}\label{prop:bundle}
The stable object \(S\) of Lemma~\ref{lem:end} is an exceptional bundle.
\end{prop}
\begin{proof}
Assume that \(S\) has non-zero cohomology in negative degree. We will
construct an iterated self-extension of \(S\) of length \(n\) and a map
to \(k_{x}\) contradicting Lemma~\ref{lem:uniserial}.

\parthead{Step 1. Choosing two exceptional summands}
Write \(U=H^{0}(S)\) and \(W=H^{-1}(S)\). The connecting map
\(U\to(\tau_{\leq-1}S)[1]\) is non-zero since \(S\) is indecomposable.
The vanishing of \(\Hom(U,(\tau_{\leq-2}S)[i])\) for \(i=1,2\) gives
\[
 \Hom(U,(\tau_{\leq-1}S)[1])\cong\Ext^{2}(U,W)
          \cong\Hom(W,U(-3))^{*}.
\]
Thus \(W\ne0\). Using Lemma~\ref{lem:coh}, choose decompositions
\[
 U=A\oplus A',\qquad W=B\oplus B'
\]
with \(A\) of maximal slope among the exceptional summands of \(U\)
and \(B\) of minimal slope among those of \(W\). Since
\(\Hom(W,U(-3))\ne0\), slope stability gives
\(\mu(A)-\mu(B)\geq3\). This is the only consequence of the non-zero
connecting map that we need. Its component \(A\to B[2]\) may vanish.

Let \(D=\tau_{\geq-1}S\) with connecting map \(\delta\colon U\to W[2]\).
Let \(V\) and \(M\) be the homotopy fibres of \(\delta|_{A}\) and
\(\pr_{B}[2]\circ\delta|_{A}\), respectively. Applying the octahedral
axiom to the inclusion of \(A\) and the projection onto \(B\) gives
the following triangles, together with the truncation triangle for \(S\).
\begin{equation}\label{eq:restore}
\begin{aligned}
 B[1]&\longrightarrow M\longrightarrow A\longrightarrow B[2],\\
 B'[1]&\longrightarrow V\longrightarrow M\longrightarrow B'[2],\\
 V&\longrightarrow D\longrightarrow A'\longrightarrow V[1],\\
 \tau_{\leq-2}S&\longrightarrow S\longrightarrow D
                \longrightarrow(\tau_{\leq-2}S)[1].
\end{aligned}
\end{equation}

\needspace{9\baselineskip}
\parthead{Step 2. Constructing a class on \(M\)}
The degree-two morphism groups for \(A\) and \(B[1]\) are
\[
 \Ext^{2}(A,A),\quad \Ext^{2}(B,B),\quad
 \Ext^{3}(A,B),\quad \Ext^{1}(B,A).
\]
The first two vanish by exceptionality, the third by dimension and the last by
\eqref{eq:drezet}.
Hence \(\Hom^{2}(M,M)=0\). The first triangle of \eqref{eq:restore} gives surjections
\[
 \Hom^{1}(M,M)\twoheadrightarrow\Hom^{1}(M,A)
             \twoheadrightarrow\Hom(B,A).
\]
Indeed the two cokernels embed in \(\Hom(M,B[3])=0\) and
\(\Ext^{2}(A,A)=0\), respectively. The composite sends \(u\) to
\(H^{-1}(u)\colon B\to A\).

Fix a non-zero map \(a_{0}\colon A\to k_{x}\), and let
\(a\colon M\to A\xrightarrow{a_{0}}k_{x}\) be the composite.
As \(\Ext^{i}(A,k_{x})=0\) for \(i=1,2\), restriction to \(B[1]\)
identifies \(\Hom^{1}(M,k_{x})\) with \(\Hom(B,k_{x})\).
Under this identification the map \(a_{*}\) of Construction~A is
\[
 u\longmapsto H^{-1}(u)\longmapsto a_{0}\circ H^{-1}(u).
\]

Set \(\cE=B^{\vee}\otimes A\). For \(j=0,1\) the Koszul resolution of \(I_{x}\) gives
\[
 0\longrightarrow\cE(-j-2)\longrightarrow\cE(-j-1)^{\oplus2}
  \longrightarrow\cE(-j)\otimes I_{x}\longrightarrow0.
\]
Since \(j+2\leq3\leq\mu(A)-\mu(B)\), \eqref{eq:drezet} gives
\(H^{1}(\cE(-j-1))=H^{2}(\cE(-j-2))=0\). Hence
\(H^{1}(\cE(-j)\otimes I_{x})=0\), so both \(\cE\) and \(\cE(-1)\)
are generated by global sections at \(x\).

For \(j=0\), evaluation at \(x\) followed by \(a_{0}\) gives a surjection
\(\Hom(B,A)\twoheadrightarrow\Hom(B,k_{x})\), so \(a_{*}\) is surjective.
For \(j=1\), take a non-zero map \(B\to A(-1)\). Multiplication by the
equation of a line through \(x\) gives a non-zero \(h\colon B\to A\) with
\(h|_{x}=0\). Any lift \(u\in\Hom^{1}(M,M)\) of \(h\) lies in \(\ker a_{*}\).
Construction~A gives \(M_{n}\to k_{x}\) restricting to \(a\) on \(M\),
with \(H^{-1}(u_{M,j})=h\) for all \(j\geq2\).

\parthead{Step 3. Extending the map to \(S_{n}\)}
Apply Construction~B successively to the last three triangles of
\eqref{eq:restore}, taking split iterated extensions of \(B'[1]\),
\(A'\) and \(\tau_{\leq-2}S\). The required vanishings are
\[
 \Hom(M,B'[3])=0,\qquad \Hom(A',V[2])=0,\qquad
 \Hom(D,(\tau_{\leq-2}S)[2])=0 .
\]
For the first, use \(\Ext^{3}(A,B')=0\) and
\(\Ext^{2}(B,B')^{*}\cong\Hom(B',B(-3))=0\) by minimality of
\(\mu(B)\). For the second, use the triangle \(W[1]\to V\to A\to W[2]\)
and the equalities
\(\Ext^{3}(A',W)=0\) and
\(\Ext^{2}(A',A)^{*}\cong\Hom(A,A'(-3))=0\) by maximality of \(\mu(A)\).
For the third, the smallest possible degree of an Ext group between
cohomology sheaves is \((-1)-(-2)+2=3\).

Since \(\Ext^{1}((A')^{\oplus n},k_{x})=0\), the triangle
\(V_{n}\to D_{n}\to(A')^{\oplus n}\to V_{n}[1]\) allows us to extend
\(V_{n}\to M_{n}\to k_{x}\) to \(D_{n}\). Precompose with \(S_{n}\to D_{n}\).
By compatibility with the first factors, the restriction to \(S\) comes
from a map \(U\to k_{x}\) whose \(A\)-component is \(a_{0}\ne0\).

\parthead{Step 4. Non-vanishing}
Fix \(j\geq2\) and set \(\partial_{Y}=H^{-1}(u_{Y,j})\colon H^{-1}(Y)\to H^{0}(Y)\).
The maps in \eqref{eq:restore} act on cohomology as follows.
\[
\begin{array}{ccc}
 \toprule
 \text{Morphism} & H^{-1} & H^{0}\\
 \midrule
 V\to M & W\twoheadrightarrow B & A\xrightarrow{\sim}A\\
 V\to D & W\xrightarrow{\sim}W & A\hookrightarrow U\\
 S\to D & W\xrightarrow{\sim}W & U\xrightarrow{\sim}U\\
 \bottomrule
\end{array}
\]
By \eqref{eq:nat} and \(\partial_{M}=h\), we obtain
\[
 \partial_{V}=h\circ\pr_{B},\qquad
 \partial_{S}=\partial_{D}=\operatorname{in}_{A}\circ h\circ\pr_{B}\ne0.
\]
Indeed \(\pr_{B}\) is surjective and \(\operatorname{in}_{A}\) is injective.
Thus each \(u_{S,j}\ne0\), contradicting Lemma~\ref{lem:uniserial} by Step~3
and \(n=\ell_{x}+1\). Hence \(S\simeq H^{0}(S)\). By Lemma~\ref{lem:coh}
and \(\End(S)=\C\), it is a single exceptional bundle.
\end{proof}

\section{Projection away from a simple exceptional object}\label{sec:quotient}

Write \(E=S\) for the bundle given by Proposition~\ref{prop:bundle}.
Rotate \(\sigma\) so that \(p=1\), and set
\[
 \cA=\cP((0,1]),\qquad \cU=\cP(>0),\qquad \cV=\cP(\leq0).
\]
Every non-zero subquotient in \(\cA\) of an object of phase one has
zero imaginary part and hence also has phase one. Thus \(E\) is simple
in \(\cA\). By \eqref{eq:aisle} we have
\begin{equation}\label{eq:bound}
 \cU\subseteq D^{\leq0}_{\Coh}(X).
\end{equation}

We first record a general observation, which we shall also use for a
Kronecker quiver. For an exceptional object \(E\), write
\(E^{\perp}=\{F\mid\Hom^{i}(E,F)=0\text{ for all }i\in\Z\}\) and define
\({}^{\perp}E\) similarly. Let \(Q\) be the left adjoint to the inclusion
of \(E^{\perp}\) and \(R\) the right adjoint to the inclusion of
\({}^{\perp}E\). We use the projection triangles
\[
\begin{aligned}
 \RHom(E,F)\otimes E &\longrightarrow F\longrightarrow QF
   \longrightarrow\bigl(\RHom(E,F)\otimes E\bigr)[1],\\
 RF &\longrightarrow F\longrightarrow\RHom(F,E)^{*}\otimes E
    \longrightarrow RF[1].
\end{aligned}
\]
Here and below the images of subcategories under a functor are taken
up to isomorphism.

\entry{Lemma 5. Recovering the aisle from the quotient}{mark.quotient}
\begin{lem}\label{lem:quotient}
Let \((\cU,\cV)=(D^{\leq0}_{\cA},D^{\geq1}_{\cA})\) be a bounded
\(t\)-structure in either of the derived categories above. Suppose that
\(E\) is exceptional and simple in \(\cA\). Then \((Q\cU,Q\cV)\) is a
bounded \(t\)-structure on \(E^{\perp}\) with heart \(\cB=Q\cA\), and
\(Q\) is \(t\)-exact. Moreover,
\begin{equation}\label{eq:reconstruct}
 F\in\cU\quad\Longleftrightarrow\quad
 QF\in Q\cU\quad\text{and}\quad \Hom^{<0}(F,E)=0.
\end{equation}
If \(M\in\cB\) and \(\Hom^{<0}(M,E)=0\), then \(M\in\cA\).
\end{lem}
\begin{proof}
We first show that \(R\cU\subseteq\cU\). For \(F\in\cU\) we have
\(\Hom^{<0}(F,E)=0\), so \(\RHom(F,E)^{*}\otimes E\in\cU\).
The second arrow in the second projection triangle induces
\[
 H^{0}_{\cA}(F)\longrightarrow
 \Hom(H^{0}_{\cA}(F),E)^{*}\otimes E .
\]
This is an epimorphism. Otherwise its cokernel would have a simple
quotient isomorphic to \(E\), giving a non-trivial linear relation
among the elements of a basis of \(\Hom(H^{0}_{\cA}(F),E)\).
The cohomology sequence now gives \(RF\in\cU\).

For \(F\in\cU\) and \(G\in\cV\) we obtain
\[
 \Hom(QF,QG)\cong\Hom(RF,QG)\cong\Hom(RF,G)=0
\]
from the projection triangles. Applying \(Q\) to truncation triangles
gives the required decompositions in \(E^{\perp}\). The shift inclusions
and boundedness follow from those of the initial \(t\)-structure.
By construction \(Q\) is \(t\)-exact, and every \(M\) in the new heart
satisfies
\[
  M\simeq H^{0}_{\cB}(QM)\simeq QH^{0}_{\cA}(M).
\]
Hence \(\cB=Q\cA\).

Suppose \(QF\in Q\cU\). Choose \(F'\in\cU\) with \(QF\simeq QF'\).
Since \(R\) kills \(E\), we have
\(RF\simeq RQF\simeq RF'\in\cU\). If also \(\Hom^{<0}(F,E)=0\),
then \(\RHom(F,E)^{*}\otimes E\in\cU\), so the second projection
triangle gives \(F\in\cU\). The converse is immediate. Finally, for
\(M\in\cB\), adjunction gives
\(\Hom(\cU[1],M)\cong\Hom(Q\cU[1],M)=0\).
Together with \eqref{eq:reconstruct} this proves the last assertion.
\end{proof}

\parthead{The right orthogonal on the plane}
Return to the exceptional bundle \(E\) on \(X\). By
\cite[Propositions~2.9, 2.10 and Theorem~6.11]{KO}, it extends to a full
exceptional collection of vector bundles. By cyclically shifting the
collection along its helix, we can put \(E\) last. Write the resulting
triple as \((F_{1},F_{2},E)\).

For later use, let \(A,B\) be exceptional bundles with \(\chi(B,A)=0\),
and set \(u=\rk A,\ e=\rk B,\ \delta=\mu(B)-\mu(A)\).
With the convention
\(\Delta(F)=\mu(F)^{2}/2-\operatorname{ch}_{2}(F)/\rk F\),
exceptionality gives \(\Delta(A)=(1-u^{-2})/2\) and
\(\Delta(B)=(1-e^{-2})/2\). Riemann--Roch gives
\begin{equation}\label{eq:RR}
 3\delta=\delta^{2}+e^{-2}+u^{-2},\qquad
 \chi(A,B)=3ue\delta .
\end{equation}
In particular \(\delta>0\), so \eqref{eq:drezet} gives
\(\dim\Hom(A,B)=3ue\delta>0\) and \(\Ext^{i}(A,B)=0\) for \(i>0\).
Thus the triple \((F_{1},F_{2},E)\) is strong.

Let \(K_{m}\) be the quiver with two vertices and
\(m=\dim\Hom(F_{1},F_{2})\) parallel arrows from the first vertex to the
second. By \eqref{eq:RR}, \(m\geq3\), since \(ue\delta\) is a positive
integer. We use the equivalence and the standard heart
\[
 \cK=E^{\perp}\simeq D^{b}(\rep K_{m}),\qquad
 \cH=\ex{F_{1}[1],F_{2}}\simeq\rep K_{m}.
\]
To fix the orientation, put
\(P=\Cone(F_{1}\to\Hom(F_{1},F_{2})^{*}\otimes F_{2})\), where the
map is the coevaluation. The defining triangle gives
\[
 \RHom(P,F_{2})=0,\qquad
 \RHom(F_{2},P)\simeq\C^{m},\qquad
 \RHom(P,P)\simeq\C .
\]
All vector spaces on the right are in degree zero. As \(P,F_{2}\)
generate \(\cK\), the object \(P\oplus F_{2}\) is tilting. The simple
objects at the source and the sink are \(F_{1}[1]\) and \(F_{2}\),
respectively.

\parthead{Positivity on the quotient heart}
Write \(\cB=Q\cA\) and \(f=(\Imag Z)|_{K_{0}(\cK)}\).
Since \(Z(E)\) is real, \(\Imag Z\) factors through the quotient by
\(\Z[E]\). We claim that
\begin{equation}\label{eq:pos}
 f(M)>0\qquad\text{for every }0\ne M\in\cB .
\end{equation}
Indeed \(M\simeq QH^{0}_{\cA}(M)\), so \(f(M)=\Imag Z(H^{0}_{\cA}(M))\geq0\).
By \eqref{eq:generic}, \(f\) has no non-zero integral class in its kernel,
since \(\Lambda=K_{0}(\cK)\oplus\Z[E]\). Every indecomposable object of
\(\cK\) is a shift of a non-zero module by heredity, so its class is
non-zero. Applying the preceding argument to each indecomposable summand
of \(M\) proves \eqref{eq:pos}.

\entry{Lemma 6. A lower bound on the shift}{mark.shift}
\begin{lem}\label{lem:shift}
If \(F\) is an exceptional bundle and \(F[r]\in\cB\), then \(r\geq1\).
\end{lem}
\begin{proof}
We have \(\chi(E,F)=0\). Apply \eqref{eq:RR} with \(A=F\), \(B=E\).
Writing \(h=\dim\Hom(F,E)=3ue\delta\), we obtain
\[
 eh-u=ue^{2}\delta^{2}+\frac{e^{2}}{u}>0 .
\]
Since \(F[r]\in Q\cU\), the identities \(RQ\simeq R\) and
\(R\cU\subseteq\cU\) give \(R(F[r])\in\cU\). On the other hand,
the second projection triangle gives
\[
 H^{1}(RF)\cong\coker\bigl(F\longrightarrow E^{\oplus h}\bigr)\ne0
\]
because the target has larger rank. This non-zero sheaf occurs in
degree \(1-r\) in \(R(F[r])\). Now \eqref{eq:bound} gives \(1-r\leq0\).
\end{proof}

\section{Bounded hearts in the Kronecker category}\label{sec:kronecker}

We keep the identification \(\cK\simeq D^{b}(\rep K_{m})\) and the
standard heart \(\cH\) from Section~\ref{sec:quotient}. An abelian category
is a length category if every object admits a finite composition series.
The following result describes the position of a bounded heart which
fails this condition.

\entry{Lemma 7. Hearts which are not length categories}{mark.heart}
\begin{lem}\label{lem:hereditary}
Let \(\cB\) be a bounded heart in \(\cK\). If \(\cB\) is not a length
category, there exist an integer \(d\) and a torsion pair
\((\cT,\cF)\) in \(\cH\) such that
\[
 \cB=\ex{\cF[d+1],\cT[d]},\qquad
 F_{1}[1]\in\cT,\qquad F_{2}\in\cF .
\]
\end{lem}
\begin{proof}
Put \(\cU_{\cB}=D^{\leq0}_{\cB}\). Let \(d\) be the least integer for
which \(N[d]\in\cU_{\cB}\) for some non-zero \(N\in\cH\).
Such integers exist by boundedness. For a uniform lower bound, choose an
injective cogenerator \(I\) of \(\cH\). For \(j\ll0\) we have
\(I[j]\in D^{\geq1}_{\cB}\), which excludes \(N[j]\in\cU_{\cB}\)
for every non-zero \(N\in\cH\) since \(\Hom(N,I)\ne0\).

Replace \(\cB\) temporarily by \(\cB[-d]\), so that \(d=0\), and put
\(\cN=\cH\cap\cU_{\cB}\). Every object of \(\cK\) is a direct sum of
shifts of modules. Minimality of the chosen shift therefore gives
\(\cU_{\cB}\subseteq D^{\leq0}_{\cH}\).
In particular \(\Hom(\cU_{\cB}[1],\cH)=0\), so \(\cN\subseteq\cB\).

Consider the truncation triangle
\[
 J\longrightarrow I\longrightarrow I'\longrightarrow J[1],
 \qquad J=\tau^{\leq0}_{\cB}I .
\]
The object \(J\) is a direct sum of non-negative shifts of modules.
A summand in strictly positive shift has no morphisms to \(I\), contradicting
the isomorphism \(\Hom(U,J)\cong\Hom(U,I)\) for \(U\in\cU_{\cB}\)
applied to that summand. Thus \(J\in\cN\). Applying the same isomorphism
to any non-zero \(N\in\cN\) gives \(J\ne0\). The exact sequence
\[
 \Hom(J,I')\longrightarrow\Hom^{1}(J,J)\longrightarrow\Hom^{1}(J,I)
\]
has zero outer terms by orthogonality and injectivity. Hence \(J\) is
a rigid module.

\parthead{Rigid modules}
We recall two elementary facts. An indecomposable rigid module is
exceptional, and two non-isomorphic indecomposable rigid modules have
linearly independent dimension vectors. Indeed, if \(P\) is such a
module with dimension vector \((a,b)\), then
\[
 a^{2}+b^{2}-mab=\dim\End(P)>0 .
\]
When \(a,b>0\), the larger coordinate is strictly greater than \(m/2\)
times the smaller one. Reflect at the vertex with the larger coordinate.
For an indecomposable non-simple representation the combined map out of
the source is injective and the combined map into the sink is surjective.
Otherwise a vertex simple would split off. Reflection replaces the
corresponding space by the cokernel or the kernel, respectively, and
reverses the arrows. The inverse construction recovers both the
representation and its morphisms, so indecomposability and the endomorphism
ring are preserved.

The larger coordinate is replaced by \(m\) times the smaller one minus
the larger one. This preserves the quadratic form and strictly decreases
\(a+b\). Iteration ends at a vertex simple. Reversing the sequence shows
that \(\End(P)=\C\) and that the dimension vector determines \(P\) up to
isomorphism. The quadratic form has value one, so two proportional
dimension vectors of this kind must coincide.

We will also use \(P^{\perp}\simeq D^{b}(\C\text{-}\mathrm{vect})\) for
an exceptional module \(P\). To see this, let \(H_{\mathrm{pr}}\) be a
projective generator of \(\cH\), let \(Q_{P}\) be the left projection to
\(P^{\perp}\), and put \(Y=Q_{P}H_{\mathrm{pr}}\).
The projection triangle and heredity give \(Y\in D^{\leq0}_{\cH}\).
Thus
\[
 \Hom^{1}(Y,Y)\cong\Hom^{1}(H_{\mathrm{pr}},Y)=0 .
\]
The object \(Y\) generates \(P^{\perp}\), since \(H_{\mathrm{pr}}\)
generates \(\cK\) and \(Q_{P}|_{P^{\perp}}\simeq\id\).
It is non-zero, as otherwise \(\cK=\thick(P)\) would have Grothendieck
group of rank one. Its indecomposable summands are shifts of rigid modules
with classes on the line \(\chi(P,-)=0\). They are therefore shifts of
a single exceptional module, proving the equivalence.

\parthead{The case of one isomorphism class of summands}
Suppose \(J\in\add P\) for an indecomposable module \(P\). We claim that
\(\cN=\add P\). For \(N\in\cN\), an embedding \(N\hookrightarrow I^{\oplus l}\)
in \(\cH\) factors through \(J^{\oplus l}\) by truncation. The induced map
\(N\to J^{\oplus l}\) is injective. Its cokernel is a module and lies in
\(\cU_{\cB}\), being the cone of a map between objects of the aisle.
It therefore embeds in another finite sum of copies of \(J\). Thus \(N\)
is the kernel of a map between two finite sums of copies of \(P\).
Since \(\End(P)=\C\), row and column reduction gives \(N\in\add P\).

The object \(P\) is simple in \(\cB\). Indeed, a map from an object of
\(\cB\) to \(P\) vanishes on all strictly positive shifts of modules, and
the summands in degree zero belong to \(\cN=\add P\). Every non-zero
such map is therefore a split epimorphism.
By Lemma~\ref{lem:quotient}, the functor \(Q_{P}\) restricts to an
exact functor from \(\cB\) onto a bounded heart in \(P^{\perp}\). Every bounded heart in
\(D^{b}(\C\text{-}\mathrm{vect})\) is a shift of the standard heart,
so the image is a length category. The kernel of \(Q_{P}\) on \(\cB\)
is \(\add P\), since every object of \(\thick(P)\) is a finite sum
of shifts of \(P\).

It follows that \(\cB\) is a length category as well. Indeed, the image
of any ascending or descending chain of subobjects of a fixed \(M\) in
\(\cB\) stabilizes. Fix a term \(M_{0}\) in the resulting tail. In an
ascending chain the quotients \(M_{j}/M_{0}\) are sums of copies of
\(P\) embedded in \(M/M_{0}\). Their multiplicities are bounded by
\(\dim\Hom(P,M/M_{0})\). In a descending chain the quotients
\(M_{0}/M_{j}\) are sums of copies of \(P\), with multiplicities bounded
by \(\dim\Hom(M_{0},P)\). Each strict inclusion increases the relevant
multiplicity. Both chains must therefore stabilize, a contradiction.

\parthead{The case of two non-isomorphic summands}
The module \(J\) must have at least two non-isomorphic indecomposable
summands. If \(N[j]\in D^{\geq1}_{\cB}\) for a module \(N\) and \(j\geq1\),
then \(J[j],J[j-1]\in\cU_{\cB}\) give
\(\Hom(J,N)=\Ext^{1}(J,N)=0\). The two summands have independent classes.
Non-degeneracy of the Euler pairing forces \([N]=0\), so \(N=0\).
Heredity now gives \(D^{\geq1}_{\cB}\subseteq D^{\geq0}_{\cH}\).
Taking left orthogonals, we obtain
\[
 D^{\leq-1}_{\cH}\subseteq\cU_{\cB}\subseteq D^{\leq0}_{\cH}.
\]

Put \(\cT=\cH\cap\cB\) and \(\cF=\cH\cap\cB[-1]\).
For \(N\in\cH\), its truncation triangle with respect to \(\cB\) is
\(T\to N\to F\to T[1]\) with \(T\in\cU_{\cB}\) and
\(F\in D^{\geq1}_{\cB}\). Taking \(\cH\)-cohomology shows that \(T,F\)
are modules and gives an exact sequence \(0\to T\to N\to F\to0\).
The aisle inclusions imply \(T\in\cT\) and \(F\in\cF\).
Since \(\Hom(\cT,\cF)=0\), this is a torsion pair.
Conversely, the \(\cH\)-cohomology of any object of \(\cB\) is concentrated
in degrees \(-1,0\). The corresponding shifted cohomology objects are
direct summands by heredity. Hence \(\cB=\ex{\cF[1],\cT}\).

The torsion class \(\cT\) is proper, since otherwise \(\cB=\cH\) would
be a length category. It contains two non-isomorphic indecomposable
summands of \(J\), so one has non-zero source space and admits the
source simple \(F_{1}[1]\) as a quotient. Thus \(F_{1}[1]\in\cT\).
If \(\cT\) also contained the sink simple \(F_{2}\), it would be all
of \(\cH\). Since every non-zero map to \(F_{2}\) is an epimorphism,
\(\Hom(\cT,F_{2})=0\), whence \(F_{2}\in\cF\). Restoring the shift
\(d\) proves the assertion.
\end{proof}

\section{Recovering the stability condition}\label{sec:recover}

We return to \(\cB=Q\cA\). By \cite[Proposition~2.2 and
Definition~2.3]{Li}, to show that \(\sigma\) is algebraic it suffices
to find a full exceptional triple of vector bundles \((G_{1},G_{2},G_{3})\)
which are \(\sigma\)-stable of phases satisfying
\begin{equation}\label{eq:Li}
 \phi_{1}<\phi_{2}<\phi_{3},\qquad \phi_{1}+1<\phi_{3}.
\end{equation}
We shall use the fact that an inclusion of bounded hearts in the same
triangulated category is an equality. Indeed, boundedness gives inclusions
of the corresponding aisles and coaisles in the same direction, while
orthogonality gives the reverse inclusions.

\entry{Case 1. A quotient heart of finite length}{mark.finite}
\noindent\textbf{Case 1. The quotient heart is a length category.}
Since \(K_{0}(\cB)\cong\Z^{2}\), the heart \(\cB\) has exactly two
simple objects up to isomorphism. By heredity, write them as \(P[a],T[b]\)
for modules \(P,T\) and integers \(a\geq b\). We first show that the two
simples can be ordered to form a full exceptional pair.

If \(a=b\), then \(\cB\subseteq\cH[a]\), hence equality holds. The assertion
follows from the description of the standard heart. Suppose \(a>b\).
Since all morphisms of non-positive degree between distinct simples vanish,
\[
 \begin{aligned}
 \Hom(T,P)&=\Hom^{b-a}(T[b],P[a])=0,\\
 \Ext^{1}(T,P)&=\Hom^{1+b-a}(T[b],P[a])=0 .
 \end{aligned}
\]
Thus \(\Hom^{\bullet}(T,P)=0\) by heredity.
Boundedness and finite length imply that every object of \(\cK\) is a
finite extension of shifts of \(P\) and \(T\). It follows that
\(\cK=\langle\thick(P),\thick(T)\rangle\) is a semiorthogonal decomposition.
For clarity, let \(\mathcal X*\mathcal Y\) consist of the middle terms of
triangles with first term in \(\mathcal X\) and third term in \(\mathcal Y\).
This operation is associative by the octahedral axiom. Every triangle
defining an object of \(\thick(P)*\thick(T)\) splits by orthogonality,
so we can reorder the factors to obtain
\(\cK=\thick(T)*\thick(P)\).

Choose an injective cogenerator \(I\) of \(\cH\) and take its decomposition
triangle
\[
 J\longrightarrow I\longrightarrow K\longrightarrow J[1],
 \qquad J\in\thick(T),\quad K\in\thick(P).
\]
For \(U\in\thick(T)\) we have
\(\Hom^{\bullet}(U,J)\cong\Hom^{\bullet}(U,I)\). In particular \(J\ne0\),
as is seen by taking \(U=T\). A summand of \(J\) which is a non-zero
shift of a module would have no maps to \(I\), by injectivity. Applying
the isomorphism to this summand excludes it. Hence \(J\) is a module and
\(\Ext^{1}(J,J)=\Ext^{1}(J,I)=0\).

Since \(\chi(J,P)=\chi(T,P)=0\), the non-zero classes \([J]\) and \([T]\)
lie on the same line. Thus \(\chi(J,J)>0\) implies \(\chi(T,T)>0\).
The classes \([P],[T]\) form an integral basis, in which the Euler matrix
is triangular of determinant one. Both diagonal entries must therefore be
one. The endomorphism rings of \(P\) and \(T\) are \(\C\) by simplicity
in \(\cB\) up to shift. Hence \(P,T\) are exceptional.

By \cite[Propositions~2.9 and 2.10]{KO}, we can now write the simples
in exceptional order as \(G_{1}[r],G_{2}[s]\), where
\((G_{1},G_{2},E)\) is a full exceptional triple of vector bundles.
Lemma~\ref{lem:shift} gives \(r,s\geq1\). By \eqref{eq:RR} and
\eqref{eq:drezet}, there is a non-zero morphism \(G_{1}\to G_{2}\).
It gives a morphism of degree \(r-s\) between the two simples, so \(r>s\).
Since \(r,s\geq1\), neither simple has negative-degree morphisms to \(E\).
Lemma~\ref{lem:quotient} gives
\[
 G_{1}[r],\ G_{2}[s],\ E\in\cA .
\]
These objects form a full Ext-exceptional collection, meaning that
all morphisms of non-positive degree between distinct terms vanish.
Their extension closure is a bounded heart with these three simple
objects \cite[Lemmas~3.14 and 3.16]{Macri}. By inclusion this heart equals
\(\cA\), so all three objects are stable. If the first two have phases
\(\theta_{1},\theta_{2}\in(0,1]\), then the phases of the three bundles
are \(\theta_{1}-r,\theta_{2}-s,1\). They satisfy \eqref{eq:Li} since
\(r>s\geq1\). Thus \(\sigma\) is algebraic.

\entry{Case 2. A quotient heart of infinite length}{mark.infinite}
\noindent\textbf{Case 2. The quotient heart is not a length category.}
Use the notation of Lemma~\ref{lem:hereditary}. We have
\(F_{2}[d+1]\in\cB\), so Lemma~\ref{lem:shift} gives \(d\geq0\). Set
\[
 L=F_{1}[d+1],\qquad N=F_{2}[d],\qquad \cG=\cH[d]=\ex{L,N}.
\]
Every object \(M\) of \(\cB\) satisfies \(\Hom^{<0}(M,E)=0\), since
\(\cB\subseteq\ex{\cH[d+1],\cH[d]}\) and \(d\geq0\).
By Lemma~\ref{lem:quotient}, \(\cB\subseteq\cA\).
This inclusion is exact, since short exact sequences in both hearts
are induced by triangles.

\parthead{The orientation of the central charge}
Since \(L,N[1]\in\cB\), we may write, by \eqref{eq:pos},
\[
 Z(L)=x_{1}+iy_{1},\qquad Z(N)=x_{2}-iy_{2},\qquad y_{1},y_{2}>0 .
\]
Let \(\ell\) be the linear function on \(K_{0}(\cK)\) induced by length
in \(\cG\). The functions \(\ell,f\) form a basis of the real dual of this
rank-two lattice. In these coordinates we have
\[
 (\Real Z)|_{K_{0}(\cK)}=a\ell+bf,\qquad
 a=\frac{x_{1}y_{2}+x_{2}y_{1}}{y_{1}+y_{2}} .
\]
Genericity gives \(a\ne0\). We claim that \(a>0\).

Take an object \(M\) of infinite length in \(\cB\) and a strictly
ascending or strictly descending infinite chain of subobjects \(M_{j}\)
of \(M\). The numbers \(f(M_{j})\) are pairwise distinct by
\eqref{eq:pos} and lie in \([0,f(M)]\). As
\(\cB\subseteq D^{[-1,0]}_{\cG}\), we have injections
\(H^{-1}_{\cG}(M_{j})\hookrightarrow H^{-1}_{\cG}(M)\).
In particular,
\[
 \ell(M_{j})=\ell(H^{0}_{\cG}(M_{j}))-\ell(H^{-1}_{\cG}(M_{j}))
       \geq-\ell(H^{-1}_{\cG}(M)).
\]
The lattice is discrete in the \((\ell,f)\)-coordinates. If
\(\ell(M_{j})\) were bounded above, we would have infinitely many
distinct lattice points in a compact rectangle. Thus \(\ell(M_{j})\)
is unbounded above.

On the other hand, in \(\cA\) let \(M'\subseteq M\) be the HN truncation
with phases strictly greater than \(1/2\). For any subobject
\(D\subseteq M\) in \(\cA\), we have
\[
 \Real Z(D\cap M')\geq\Real Z(M'),\qquad
 \Real Z(D/(D\cap M'))\geq0 .
\]
Indeed, all HN factors of \(M'/(D\cap M')\) have phase greater than
\(1/2\), and \(D/(D\cap M')\) embeds into \(M/M'\), whose HN factors
have phase at most \(1/2\). Consequently \(\Real Z(D)\geq\Real Z(M')\).
By exactness of \(\cB\subseteq\cA\) we can apply this to the \(M_{j}\).
Since \(f(M_{j})\) is bounded, we obtain \(a\geq0\). As \(a\ne0\), this gives
\begin{equation}\label{eq:orientation}
 x_{1}y_{2}+x_{2}y_{1}>0.
\end{equation}

\parthead{An algebraic stability condition with central charge \(Z\)}
Choose arguments \(\pi\alpha,\pi\beta\) of \(Z(L),Z(N)\) with
\(\alpha\in(0,1)\), \(\beta\in(-1,0)\). The left hand side of
\eqref{eq:orientation} is
\(|Z(L)||Z(N)|\sin(\pi(\alpha-\beta))\).
Since \(0<\alpha-\beta<2\), we get \(\alpha-\beta<1\).
Choose \(\alpha<c<1+\beta\). Then
\[
 S_{1}=L[1]=F_{1}[d+2],\qquad
 S_{2}=N[1]=F_{2}[d+1],\qquad S_{3}=E
\]
have prescribed phases \(1+\alpha,1+\beta,1\) in \((c,c+1)\).
As \(d\geq0\), they form a full Ext-exceptional collection.
By \cite[Lemma~3.14]{Macri}, their extension closure is a bounded heart.
It is a length category with simples \(S_{1},S_{2},S_{3}\). Indeed, the
classes of these objects form a basis, and each object of the heart has
a finite filtration by them.

On this heart \(e^{-i\pi c}Z\) is a stability function with the HN property,
since the composition multiplicities of subobjects of a fixed object are
bounded. The three \(Z(S_{i})\) lie in a sector of angle strictly less
than \(\pi\). Projection onto its bisector gives an \(\epsilon>0\) such that
\[
 \left|\sum_{i=1}^{3}m_{i}Z(S_{i})\right|\geq
     \epsilon\sum_{i=1}^{3}m_{i}\qquad(m_{i}\in\Z_{\geq0}).
\]
This proves the support property for the \(\ell^{1}\)-norm in the basis
\([S_{i}]\). Rotating back, we obtain a stability condition
\(\tau=(Z,\cP_{\tau})\) with
\[
 \cP_{\tau}((c,c+1])=\ex{L[1],N[1],E}.
\]
The three simples are stable. The phases of \(F_{1},F_{2},E\) are
\(\alpha-d-1,\beta-d,1\), which satisfy \eqref{eq:Li} because
\(\alpha-\beta<1\) and \(d\geq0\). Thus \(\tau\) is algebraic.

\parthead{Comparison of hearts}
Write \(\cA_{\tau}=\cP_{\tau}((0,1])\). Inside
\(\cP_{\tau}((c,c+1])\), the category \(\cG[1]\) is the Serre subcategory
generated by the first two simples. For \(0\ne T\in\cT\), every non-zero
quotient of \(T[d+1]\) in this heart belongs to \(\cT[d+1]\), since
\(\cT\) is closed under quotients in \(\cH\). Its central charge has
strictly negative imaginary part by \(\cT[d]\subseteq\cB\) and
\eqref{eq:pos}. Applying this to the last HN quotient gives
\(\phi^{-}_{\tau}(T[d+1])>1\), as \(0<c<1\). Thus \(T[d]\in\cA_{\tau}\).

Similarly, for \(0\ne P\in\cF\) every non-zero subobject of \(P[d+1]\)
belongs to \(\cF[d+1]\subseteq\cB\), so its central charge has strictly
positive imaginary part. The first HN subobject gives
\(\phi^{+}_{\tau}(P[d+1])<1\), hence \(P[d+1]\in\cA_{\tau}\).
We conclude that \(\cB\subseteq\cA_{\tau}\).

The object \(E\) is \(\tau\)-stable of phase one, so it is simple in
\(\cA_{\tau}\). By Lemma~\ref{lem:quotient}, \(\cB_{\tau}=Q\cA_{\tau}\)
is a bounded heart in \(\cK\). Since \(Q|_{\cK}\simeq\id\), the inclusion
just proved gives \(\cB\subseteq\cB_{\tau}\), and hence
\(\cB=\cB_{\tau}\). The two quotient \(t\)-structures agree.
Formula \eqref{eq:reconstruct} now identifies the original aisles, giving
\(\cA=\cA_{\tau}\). A stability condition is determined by its heart
and central charge. Thus \(\sigma=\tau\), as required.

\entry{Proof of the Main Theorem}{mark.endproof}
\begin{proof}[Proof of the Main Theorem]
In each connected component \(\Sigma\) choose a stability condition
satisfying \eqref{eq:generic}. If the skyscraper sheaves are semistable,
Section~\ref{sec:point} shows that the chosen stability condition is
geometric. Otherwise, after duality if necessary and a rotation,
Proposition~\ref{prop:bundle} and the two cases above show that it is
algebraic. By \cite[Theorem~0.1]{Li}, both loci belong to
\(\Stab^{\dagger}(X)\). Duality preserves the geometric locus, and
rotations come from the continuous \(\C\)-action. Both operations
therefore preserve \(\Stab^{\dagger}(X)\). The original stability
condition belongs to this component, and
\(\Sigma=\Stab^{\dagger}(X)\). Contractibility follows from the same
theorem of Li.
\end{proof}

\appendix
\section{Invariance under projective transformations}\label{app:group}

We give a proof of the special case of \cite[Corollary~3.5.2]{Pol} used in
Section~\ref{sec:point}. The argument uses constant \(t\)-structures and
only requires a common open set for two fixed objects at a time.

First suppose that \(Z(\Lambda)\subseteq\Q+i\Q\). Since \(\Lambda\)
is finitely generated, \(\Imag Z(\Lambda)\) is discrete. We claim that
\(\cA=\cP((0,1])\) is noetherian. In an ascending chain of subobjects
\(A_{j}\subseteq M\), the imaginary parts \(\Imag Z(A_{j})\) are
non-decreasing and bounded above by \(\Imag Z(M)\). They stabilize,
say from \(j_{0}\) onwards. Each non-zero \(A_{j}/A_{j_{0}}\) then has
phase one and embeds into the phase-one part of \(M/A_{j_{0}}\). The
latter has finite length in \(\cP(1)\), so the chain stabilizes.

Let \(z\mapsto g_{z}\) be an elementary one-parameter additive subgroup
of \(\PGL_{3}(\C)\). For \(A\in\cA\), the objects \(g_{z*}A\) form a
family on \(X\times\mathbb A^{1}\) with fibre \(A\) at zero. Explicitly,
it is the pushforward of \(\pr_{X}^{*}A\) along the automorphism
\((x,z)\mapsto(g_{z}x,z)\) of \(X\times\mathbb A^{1}\). By the open heart property and the construction
of the constant \(t\)-structure
\cite[Proposition~2.3.7 and Theorem~3.3.6]{Pol}, the restriction of this
family to \(X\times U\) lies in the relative noetherian heart for some
affine open neighbourhood \(U\) of zero.

Multiplication by \(z-s\) on this object has non-zero kernel for only
finitely many \(s\in U\). Indeed, the kernels for any finite set of
distinct eigenvalues form an internal direct sum, as follows by polynomial
interpolation. Infinitely many non-zero kernels would contradict the
ascending chain condition. Thus for general \(s\) the cone of
multiplication by \(z-s\) belongs to the relative heart. This cone is
the pushforward of the derived fibre at \(s\). By the affine criterion
of \cite[Theorem~3.3.6(i)]{Pol}, such a pushforward belongs to the relative
heart precisely when the fibre belongs to \(\cA\). We obtain
\(g_{s*}A\in\cA\) for general \(s\).

Now fix \(A,B\in\cA\) and \(z_{0}\in\C\). Choose \(s\) such that
\(g_{(s+z_{0})*}A\) and \(g_{s*}B\) both belong to \(\cA\).
For every \(j<0\),
\[
 \Hom(g_{z_{0}*}A,B[j])
 \cong\Hom(g_{(s+z_{0})*}A,g_{s*}B[j])=0 .
\]
Boundedness gives \(g_{z_{0}*}A\in D^{\leq0}_{\cA}\), since the objects
\(B[j]\) with \(B\in\cA\) and \(j<0\) generate \(D^{\geq1}_{\cA}\)
by finite extensions. Hence \(g_{z_{0}*}\) preserves the aisle, and
applying the same argument to its inverse gives equality. It follows
that \(g_{z_{0}*}\) preserves the heart. It acts trivially on \(K_{0}(X)\),
as it fixes the classes of line bundles, so it preserves the stability
condition. The elementary additive subgroups generate \(\PGL_{3}(\C)\).
Finally, rational central charges are dense in every component by the
deformation theorem. Continuity of the action of each autoequivalence
gives the assertion for all stability conditions.\hfill\qedsymbol

\par\medskip
\needspace{11\baselineskip}
\phantomsection

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\small
\textsc{Qiuzheng College, Tsinhua University}\\[2pt]
\textit{Email address:} \href{mailto:buerbajimath@gmail.com}{\texttt{buerbajimath@gmail.com}}
\end{minipage}
\end{document}